\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[margin=27mm,headheight=15pt,headsep=14pt,footskip=24pt]{geometry}
\usepackage{microtype,fancyhdr,xcolor}
\definecolor{accent}{HTML}{145568}
\usepackage[colorlinks=true,allcolors=accent,pdfauthor={Yanzhao Wang},pdftitle={The Arithmetic Cost of Distinguishing Reed-Solomon Words at Random Points}]{hyperref}
\usepackage[nameinlink,capitalize,noabbrev]{cleveref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\F}{\mathbb F_q}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\cB}{\mathcal B}
\newcommand{\cD}{\mathcal D}
\newcommand{\A}{\mathbb A}
\newcommand{\bF}{\overline{\mathbb F}_q}
\newcommand{\id}{\mathbf{1}}
\newcommand{\tw}{\tau}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\codim}{codim}
\DeclareMathOperator{\Crit}{Crit}

\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\TV}{TV}
\DeclareMathOperator{\supp}{supp}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries The Arithmetic Cost of Distinguishing\\[3pt] Reed--Solomon Words at Random Points\par}
\vspace{9pt}
{\large Yanzhao Wang\par}
\end{center}
\begin{abstract}
Can a small number of low-degree observations distinguish a uniform Reed--Solomon word from a uniform vector when the evaluation points are part of the input? We sample $n$ distinct points uniformly over $\mathbb F_q$, with code dimension $k=\Theta(n)<n$ and $q/n\to\infty$. For polylogarithmically many observations and auxiliary field elements, constant advantage requires $T+b=\Omega(n\log\min\{q/n,n\})$, where $T$ counts arithmetic gates and $b$ bounds the bits needed to select a circuit template. Each observation has bounded formal degree in the word once earlier answers are fixed. The bound holds in every characteristic and allows arbitrary depth, sharing, adaptive interaction and terminal decisions. We derive a nonzero dual check from a gap in transcript distributions and bound the rank of its evaluations even though the observer need never compute it.
\end{abstract}

\section{Introduction}
If the points are fixed, store one nonzero dual vector. Its inner product with the word costs $O(n)$ operations and distinguishes the two distributions with advantage $1-1/q$. We ask what happens when the points arrive with the word and such preprocessing must be accounted for.

Draw the ordered list $x$ uniformly without replacement from $\F$, of characteristic $p$. Conditional on $x$, choose $y$ uniformly from one of
\[
 U_x=\{(g(x_i))_{i=1}^n:g\in\F[X],\ \deg g<k\},\qquad V=\F^n .
\]
The observer knows $x$ and sees $t$ adaptive field-valued answers about $y$. Fixing the random tape and all answer prefixes gives a shared circuit of at most $T$ arithmetic gates. For each tape there are at most $2^b$ templates across all lists and records, with up to $h$ additional field elements per execution. \Cref{def:frozen} specifies the allowed inputs and divisions.

\begin{theorem}[Adaptive observations]\label{thm:main}
Fix $d\ge1$, $\eta>0$ and $\rho>0$. Suppose $\rho n\le k<n$, $q/n\to\infty$, and each frozen answer has formal total degree at most $d$ in $y$. Put
\[
 H=\min\{q/n,n\},\quad \cB=h+(t+2)^{e_d},\quad
 e_1=1,\quad e_d=2(d-1)\mathpunct{!}\ \ (d\ge2).
\]
If some terminal decision on the points, tape and answers has acceptance probabilities differing by at least $\eta$, averaged over the points, word and tape, then
\begin{equation}\label{eq:main}
 \boxed{\quad T+b+\cB\log n=\Omega_{d,\eta,\rho}(n\log H).\quad}
\end{equation}
\end{theorem}
\noindent\textbf{In particular,} for $q\ge n^{1+\gamma}$ with fixed $\gamma>0$, polylogarithmic $t,h$ and $b=o(n\log n)$, even a one-bit decision with constant advantage costs $\Omega(n\log n)$ gates. At $q=\Theta(n\log n)$ the corresponding bound is $\Omega(n\log\log n)$ if $b=o(n\log\log n)$.

\noindent\textbf{For protocols,} if one honest strategy extends to all words in this model and the verifier, template and observation costs together are $o(n\log H)$, the honest prover alone needs $\Omega(n\log H)$ arithmetic operations (\cref{cor:protocol}).
\newpage
\subsection*{What a distinguishing bit reveals}
\paragraph{It is the entire transcript that becomes indistinguishable.}
Let $R$ be the independent random tape and $A$ the record of answers. Write $\mathsf P,\mathsf Q$ for the laws of $(x,R,A)$ in the code and ambient experiments. The pair $(x,R)$ has the same law in both, so
\[
 \TV(\mathsf P,\mathsf Q)
 =\E_{x,R}\TV\big(\mathsf P(A\mid x,R),\mathsf Q(A\mid x,R)\big).
\]
This is exactly the best possible advantage of a terminal decision. By \cref{thm:main}, if $T+b+\cB\log n=o(n\log H)$, then this distance tends to zero. Otherwise a subsequence has constant advantage. The statement is distributional in $x$.

\paragraph{The linear case explains the proof.}
Fix a list and a tape. Suppose some record $a$ has different probabilities in the two experiments. Freeze all choices along $a$. If the resulting answers are affine, the event is $My+c=a$. Uniform inputs map to uniform points of the image cosets, so $M(U_x)\subsetneq M(V)$. Choose a linear functional $\lambda$ that vanishes on $M(U_x)$ and is nonzero on $M(V)$. Then
\[
                  0\ne M^\top\lambda\in U_x^\perp .
\]
The circuit need never return these coefficients. For higher degrees we must obtain a check with a representation simple enough to bound the rank of its evaluations.

\paragraph{I. Lower the degree or keep the leading form.}
Fourier expansion of a frozen record gives a polynomial $f$ whose character means differ. Either a single difference $f(y+h)-f(y)$ retains a gap for many shifts and lowers the degree, or a linear correction gives large ambient bias with the same leading form $P$.

\paragraph{II. Recover a check.}
Large bias bounds the codimension of $\{\nabla P=0\}$. A finite Taylor correction expresses $P$ through lower-degree forms. Iterate to reach the linear case. A common Frobenius power clears all roots and gives
\[
 w\ne0,\qquad \sum_i w_i(x_i^\tw)^j=0\quad(0\le j<k),\qquad
 \tw=p^{\lfloor\log_p d\rfloor}\le d .
\]

\paragraph{III. Bound the rank from above.}
Every Taylor order of the original circuit at $y=0$ uses the same triangular system. Its inverse gives bounded-degree expressions for $w$ even at arbitrary depth. We bound the rank of their evaluations via the graph of inversion.

\paragraph{IV. Force high rank.}
On each good list turn the abundance of successful directions into a dimension bound. Vary $m=\lfloor k/3\rfloor$ points, one per pool of size $L$, and permute them. A Hankel determinant detects the set and a multivariate Vandermonde matrix detects the order. Their selectors give a diagonal matrix $\mathcal M$ satisfying
\[
 \tfrac{\eta}{2}\,2^{-b-O_d(n+\cB\log n)} L^m m!
 \ \le\ \rk\mathcal M\ \le\ 2^{O_d(T+n+\cB\log n)} m^m .
\]
Since $m^m/m!\le\mathrm e^m$, the term $m\log L=\Omega_{d,\rho}(n\log H)$ forces the cost.

\newpage
\subsection*{Two algebraic results used in the descent}
A quartic product can have bias near $1/q$ even though every linear subspace on which it vanishes has codimension at least $n/2$ (\cref{sec:examples}). We use the critical locus instead. The following results are independent of the code and the circuit. In both, $P$ is a degree-$D$ form, $D\ge2$, and $c$ is the codimension of $\Crit(P)=\{\nabla P=0\}$ over the algebraic closure. We impose no additional equation $P=0$. On a first reading one may go from \cref{sec:model} directly to \cref{sec:iterate}.

\begin{theorem}[Bias and critical codimension]\label{prop:bias}
Let $F$ over $\F$ have leading form $P$ and let $\chi$ be a nontrivial additive character. If $q\ge ((4D+5)^3+4D)^8$, then
\[
                \left|\E_{y\in\F^n}\chi(F(y))\right|\le q^{-c/16}.
\]
\end{theorem}
\begin{theorem}[Decomposition over the ground field]\label{thm:strength}
Let $K$ be perfect, $R_c=\binom{c+D-1}{D-1}-1$, and assume $K$ is infinite or $|K|>DR_c$. Over $K$ one has
\[
 P=Q^p+\sum_{\nu=1}^{l} A_\nu B_\nu,\qquad l\le(D-1)R_c .
\]
Each pair consists of forms of complementary positive degrees. The power term is absent in characteristic zero or when $p\nmid D$. Otherwise $Q$ is homogeneous of degree $D/p$. Thus the Schmidt rank is at most $(D-1)R_c$ plus one if the power term is present.
\end{theorem}
The construction uses coordinate Hasse coefficients of $P$, a single center, and a pivot inverse. We need control of the joint degree of the resulting expressions after clearing roots. The number of monomials can grow.

\medskip
\noindent{\sffamily\bfseries\color{accent}What varies and what is charged}\par
\begingroup\small
\renewcommand{\arraystretch}{1.14}
\noindent\begin{tabular}{@{}p{.26\linewidth}p{.708\linewidth}@{}}
\toprule
Quantities & Role in the argument\\\midrule
$d,\eta,\rho$ and $n,k,q$ & The first three are fixed. The field and dimensions may vary. The random tape is fixed before choosing good lists.\\[3pt]
$x,y$ and $T,b,t,h$ & The points are public. The controller learns about $y$ only through $t$ answers. A circuit uses at most $T$ gates, $h$ extra scalars and one of at most $2^b$ templates.\\[3pt]
$a,\lambda,J,B,\tw$ & A record and a frequency may depend on $x$. Coordinate and pivot labels are fixed within a class and charged separately from $b$. The twist depends only on $p,d$.\\[3pt]
$\Lambda,\mu$ and pivots & $\Lambda$ is shared in the coefficient field. The remaining parameters $\mu$, frequencies and inverse pivot entries may vary by row. Passive inputs carry them in the rank bound.\\
\bottomrule
\end{tabular}
\endgroup

\paragraph{Where the field changes.}
All probabilities and characters are over $\F$. Geometry and finite Taylor expansions inside the two proofs certify statements over the ground field. After \cref{lem:repr} the witness is a polynomial expression with no roots left. Only these expressions and the moment conditions pass to generic points in \cref{sec:comparison}. No character is evaluated there.

\newpage

\subsection{Prior work and scope}\label{sec:prior}
\paragraph{Why an output bound does not settle a decision problem.}
Strassen \cite{Str} proved nonlinear lower bounds for multipoint evaluation and interpolation over finite fields. The finite-set criterion in Slisenko \cite[pp.~105--106]{Sli} and Grigor'ev \cite[\S5, Lemma 5.1 and Theorem 5.2]{Gri} allows restricted input sets. Successive linear forms separate the points, each taking at most $s$ values once the previous values are fixed.

Consider applying this criterion directly to a function graph $S$ on a subset of $\F^m$. The $s$-set condition gives $|S\cap W|\le s^{\dim W}\deg W$ for irreducible closed $W$ over the algebraic closure. If the function takes $R$ values, the graph lies in $R$ affine $m$-planes, one per output. Thus $|S|\le R s^m$, so the expression $\log_2(|S|/s^m)$ from that criterion is at most $\log_2 R$. For a bit, this expression is at most one. We instead obtain a family of dual checks from the transcript laws and bound its evaluation rank without assuming that any check is output.

\paragraph{Decision trees.}
B\"urgisser, Clausen and Shokrollahi \cite[\S\S8.3, 8.6]{BCS} discuss graph degree and finite fields. Their Theorem~(10.1) \cite[pp.~245--246]{BCS}, attributed to Strassen \cite{Str83}, charges multiplications and divisions in equality trees over an algebraically closed field. It gives a log graph-degree bound on each output leaf, or generically on an irreducible locally closed piece with rational output. The proof invokes (8.36). On a finite domain, comparisons with constants alone identify every input but read the whole word.

Ben-Or \cite[Theorems A and B]{Ben} studies exact decision over an algebraic closure using counts over finite extensions. Grigoriev \cite{GriR} uses gradient rank for randomized trees over algebraically closed fields. In our problem the points are promised distinct. Over an extension of size $Q$, the number of legal pairs is $Q^k(Q)_n$, where $(Q)_n=Q(Q-1)\cdots(Q-n+1)$. Distinctness already supplies the falling factorial. A lower bound for recognizing the whole set of pairs need not persist under this promise.

\paragraph{Strength and singularities.}
Strength or Schmidt rank counts the fewest products of positive-degree forms summing to a given form. Some conventions subtract one. Partition rank is the corresponding multilinear notion. Ananyan and Hochster \cite[Theorem A(a)]{AH} relate strength to regularity over algebraically closed fields. Caviglia, Liang and Meng \cite[Theorem 6.2]{CLM} give explicit thresholds. Kazhdan, Lampert and Polishchuk \cite[Theorem 1.4(i)]{KLP} bound Schmidt rank by $(D-1)c_K$ for $p\nmid D$, where $c_K$ uses the closure of the ground-field points of the hypersurface singular locus. Over an algebraically closed field this gives the geometric codimension. Over finite fields rational points alone may lose dimension.

Lampert \cite[Theorems 1.6 and 1.9]{Lam} treats the singularity problem over algebraically closed fields for $D=p$ and $(D,p)=(4,2)$, and separately the large $U^p$ norm problem at degree $p$ over finite fields. In characteristic greater than $D$, Baily and Lampert \cite[Theorem 1.4(2)]{BL} give a near-linear finite-field bound in Birch rank. Chen and Ye \cite[Corollaries 7.2 and 7.6]{CY} bound the Schmidt rank of the leading form linearly in the bias exponent over finite fields with $p>D$, and strength linearly in Birch rank over perfect fields of characteristic zero or greater than $D$. Their multilinear theorem applies in all characteristics. Transferring it to a form by ordinary complete polarization can lose information when $p\le D$.

Bik, Draisma, Eggermont and Snowden \cite[\S1.6]{BDES} develop a geometric framework in characteristic zero. Bik, Draisma and Snowden \cite[Theorem 1.3]{BDS} give qualitative descent from absolute strength over semi-perfect fields. Particularly close in method, Bik, Draisma, Lampert and Ziegler \cite[Theorem 1.7]{BDLZ} obtain subalgebra generators in a derivative space from border strength in characteristic zero or greater than $D$. We need ground-field coordinate coefficients controlled by geometric gradient codimension even for $p\mid D$.

\medskip
\paragraph{Organization.}
\Cref{sec:model,sec:bias,sec:form,sec:iterate} derive the twisted check over $\F$. \Cref{sec:rank} bounds evaluation rank over an algebraically closed field. \Cref{sec:comparison} separates configurations and compares ranks. \Cref{sec:proto} applies the result to protocols.

\medskip
\noindent{\sffamily\bfseries\color{accent}Tools and their use in the proof}\par
\begingroup\small
\renewcommand{\arraystretch}{1.18}
\noindent\begin{tabular}{@{}p{.065\linewidth}p{.385\linewidth}p{.485\linewidth}@{}}
\toprule
Step & Ingredients & Argument here\\\midrule
I & Orthogonality and Parseval & Freeze prefixes and test one difference on the code or the ambient space.\\[3pt]
II & Katz's estimate \cite{Katz}, diagonal intersection \cite{KLP} and point counts \cite{LR} & Slice the ambient phase, then use coordinate coefficients and a finite Taylor expansion to lower the degree.\\[3pt]
III & B\'ezout \cite{DKS,Fulton}, Bertini \cite{Stacks} and the Hilbert function \cite{Cha} & Bound the multidegrees of inversion and the joint cost of one inverse for all expansion orders.\\[3pt]
IV & Point bounds \cite{LR}, Hankel and Vandermonde determinants & Pass to parameters separately for each list. Use exterior moments for sets and mixed radices for orders.\\
\bottomrule
\end{tabular}
\endgroup

\section{Frozen observations and Fourier reduction}\label{sec:model}
We use base-two logarithms. To prove \cref{thm:main}, suppose along a subsequence that $T+b+\cB\log n=o(n\log H)$. In particular $\cB=o(n)$ and eventually $T\le n\log n$. All asymptotic estimates below refer to this subsequence unless otherwise indicated.

\begin{definition}[Frozen execution]\label{def:frozen}
Fix a random tape independent of $x,y$. The controller knows $x$ and sees at most $t$ field elements, counting every input symbol it reads, every answer it observes and every scalar of a message available to it. It can adapt to the prefix and pad a terminated record with zeros. For a prospective record $a\in\F^t$, freeze the choices at its prefixes. The resulting map
\[
 F_a:V\longrightarrow\F^t
\]
is defined on all words. Its $j$th component is the same for records with the same prefix of length $j-1$. Each component is a polynomial in $y$ of formal total degree at most $d$ for the fixed points and prefix.

For the fixed tape all choices of $x,a$ together use at most $2^b$ templates. A template specifies wiring, addresses, constants and output choices. It is a directed acyclic circuit with at most $T$ binary operations $+,-,\times,/$ and arbitrary fan-out. Divisors are nonzero and independent of $y$. Inputs are $x,y$, the frozen history values and up to $h$ extra field scalars supplied from $x$ and known prefixes. The cost includes generating coefficients inside the circuit. Dependence on $x$ through constants or wiring outside these inputs must be covered by the template count. The final decision may be any function of the points, record and tape.
\end{definition}

This is an arithmetic bound on the joint production of the observations. After specializing $x$ and all frozen scalars, the circuit must compute each output as a formal polynomial identity in $\F[y]$, before reduction modulo $y_i^q-y_i$. For example, $y_i^q$ and $y_i$ agree on all inputs but have different linear terms at zero. Intermediate gates may have high degree. Any unobserved branching on $y$ must be implemented by the frozen map or charged as an observation. For an oracle protocol, the template includes the arithmetic of the honest table construction. Reusing a computed entry does not require recomputing it. The abstract bound also allows a smaller circuit computing just the joint observed values.

\paragraph{Reading the bound.}
A new address can change a template. A coefficient supplied through an auxiliary input consumes a scalar. These allowances matter even for a single observation.

In particular, if $\cB\log n=o(n\log H)$, then $T+b=\Omega(n\log H)$. Polylogarithmic $h,t$ suffice for every fixed degree. With polylogarithmic $h$, the bound also allows $t=O((n/\log n)^{1/4})$ at degree three and $t=O((n/\log n)^{1/12})$ at degree four. These are sufficient ranges. For $q=\Theta(n\log n)$ the lower bound is $\Omega(n\log\log n)$, and for $q\ge n^{1+\gamma}$ with fixed $\gamma>0$ it is $\Omega_\gamma(n\log n)$. No superlinear conclusion follows here for bounded $q/n$.

\subsection{From one record to one phase}
For fixed points and tape, the event of observing $a$ equals $\{F_a(y)=a\}$. For the reverse inclusion, induct on the prefix length. The next observation is precisely the one specified by the frozen component once all earlier entries match.

Write $U=U_x$ and $\chi(s)=\exp(2\pi\mathrm i\,\Tr_{\F/\mathbb F_p}(s)/p)$. For complex $G$ put $\cD(G)=\E_U G-\E_V G$ and $\delta(f)=|\cD(\chi\circ f)|$. Total variation of the record laws bounds the conditional acceptance gap. Some tape therefore has average total variation at least $\eta$. For at least an $\eta/2$ fraction of the ordered point lists it is at least $\eta/2$. Call these lists good. On each good list, a record has mass difference of magnitude at least $\eta q^{-t}$. Expanding
\[
 \id_{\{F_a(y)=a\}}
 =q^{-t}\sum_{\lambda\in\F^t}\chi\big(\lambda\cdot(F_a(y)-a)\big)
\]
gives $f=\lambda\cdot F_a$ with $\delta(f)\ge\eta q^{-t}\ge q^{-(t+1)}$ for large $q$. This adds $O(t)$ gates and $t$ scalars. For each good list fix such an $a,\lambda$.

\subsection{One shift suffices}\label{sec:shifts}
\begin{lemma}\label{lem:shift}
Suppose $\deg f=D\ge2$ and $\delta=\delta(f)\ge q^{-a}$ with $a\ge1$. For sufficiently large $q$, at least one conclusion holds.
\begin{enumerate}
\item For $h$ uniform on $U$ or on $V$ (one choice suffices), the difference $f(y+h)-f(y)$ has gap at least $\theta=q^{-4a-4}$ with probability at least $\theta$. Its degree is below $D$.
\item For some $\xi\in U^\perp$, the ambient character mean of $f(y)-\xi\cdot y$ has magnitude at least $\delta/4\ge q^{-a-1}$.
\end{enumerate}
\end{lemma}
\begin{proof}
Write $g=\chi\circ f$, $u=\E_Ug$ and $c_\xi=\E_{y\in V}g(y)\chi(-\xi\cdot y)$. Assume the second conclusion fails. In particular $|c_0|<\delta/4$, so $|u|\ge3\delta/4$. Put
\[
 C(h)=\cD\big(g(\cdot+h)\overline{g(\cdot)}\big),\qquad
 S=\sum_{\xi\in U^\perp}|c_\xi|^2 .
\]
There are two ways to average this same difference. Averaging a translate over $U$ retains exactly the frequencies in $U^\perp$. Hence
\[
                 \E_{h\in U} C(h)=|u|^2-S .
\]
If $S\le\delta^2/4$, this is at least $5\delta^2/16$.

Otherwise take the Fourier transform in $h$ over $V$. A change of variable $h\mapsto y+h$ gives, for $\xi\in U^\perp$,
\[
 \widehat C(\xi)=c_\xi\,\cD\big(\chi(\xi\cdot y)\overline{g(y)}\big)
                =c_\xi\,\overline{(u-c_\xi)} .
\]
Consequently Parseval gives $\E_{h\in V}|C(h)|^2\ge S\delta^2/4>\delta^4/16$.
In either case $|C(h)|$ is the gap of the difference. It is at most two, so if it reached $\theta$ with probability below $\theta$, its first and second moments would be at most $3\theta$ and $5\theta$, respectively. This contradicts the corresponding estimate for large $q$. Subtraction cancels the leading form.
\end{proof}

Averaging a character over $U$ detects the field-linear dual because a nonzero linear functional on $U$ is onto $\F$. In the second case only the unchanged leading form will be used. The possibly dense frequency $\xi$ never enters the representation.

\section{From ambient bias to critical codimension}\label{sec:bias}
All geometric dimensions are taken over the algebraic closure. For a form $P$ on $n$ variables set $\Crit(P)=\{x:\nabla P(x)=0\}$. Here $x$ is a geometric variable independent of the evaluation list. When $p\mid D$, imposing $P(x)=0$ as well may change this set.

Write $\beta=|\E_V\chi(F)|$ for a polynomial with leading form $P$ of degree $D$, and set $c=\codim\Crit(P)$. We prove the bound $\beta\le q^{-c/16}$.

\begin{proof}[Proof of \cref{prop:bias}]
For $c=0$ the claim is immediate. If $p=D=2$, the polar form of $P$ has rank $c$. Averaging the character of $F(x+v)-F(x)$ over $x$ gives zero unless $v$ lies in its radical. Thus $\beta^2\le q^{-c}$. We exclude these cases below.

\paragraph{Making the degree invertible.}
If $p\nmid D$, use $F_v=F$, $Q_v=P$ and $e=D$, with the parameter $v$ absent. If $p\mid D$, take $v$ uniform in $V$ and put
\[
 F_v(x)=F(x+v)-F(x),\qquad Q_v(x)=dP_x(v),\qquad e=D-1.
\]
In both cases $e\ge2$, $p\nmid e$, and $Q_v$ is the degree-$e$ part of $F_v$ in $x$, possibly zero at exceptional $v$. We have $\beta^2\le \E_v|\E_x\chi(F_v(x))|$ by averaging the difference, or by $\beta\le1$ in the first case.

The joint zero locus $Z=\{(x,v):\nabla_xQ_v(x)=0\}$ has codimension at least $c$. This only needs proof in the difference case. We use the diagonal argument in the proof of \cite[Proposition 3.1(iii)]{KLP}, spelling it out for the gradient locus. The equations are $H_P(x)v=0$, with $H_P$ the ordinary Hessian. Every irreducible component is a cone containing the origin. A maximal component meets the diagonal in dimension at least $\dim Z-n$. By the differentiated Euler identity
\[
                     H_P(x)x=(D-1)\nabla P(x),
\]
the diagonal intersection identifies with $\Crit(P)$, since $D-1$ is a unit. Hence $\dim Z-n\le n-c$. In particular $Q_v$ is nonzero as a joint polynomial.

\paragraph{Random sections.}
Take a uniform $n\times c$ matrix $M$, independent of $v$, and write $h_0=\lfloor c/2\rfloor$. Call the pair bad if
\begin{equation}\label{eq:bad}
 \dim\{[u]\in\PP^{c-1}:M^\top\nabla Q_v(Mu)=0\}\ge h_0 .
\end{equation}
This includes identically zero sections. A bad projective solution set meets a fixed linear $\PP^{c-1-h_0}$. For fixed $[u]$ in that space, change the column basis of $M$ so that its first column is $x=Mu$. If $\nabla Q_v(x)=0$, the preceding joint codimension estimate gives at least $c$ conditions. Otherwise the first equation is $eQ_v(x)=0$ by Euler's identity. It costs one dimension in the joint $(x,v)$ space. Each remaining column satisfies an independent nontrivial linear equation. The codimension is again at least $c$. Varying $[u]$ in the chosen linear space leaves codimension at least $h_0+1$ for the closure of the incidence image in parameter space.

Cover the linear space by at most $c$ affine charts. On each there are $c$ equations of total degree at most $2D$, including the parameters. Affine B\'ezout \cite[Theorem 1.1]{LR} bounds the cumulative degree by $(2D)^c$ per chart. Linear projection cannot increase it. Indeed, for each irreducible component, slice the closure of its image by a general complementary linear space. Its degree counts the resulting points, which lie in the actual image. Their nonempty fibers are disjoint closed subsets forming the entire inverse slice, so there are at least that many components, bounded by the original degree by the same B\'ezout inequality. An affine closed set of dimension $m$ and cumulative degree $\Delta$ (sum of the degrees of all irreducible components) has at most $\Delta q^m$ rational points even if its components are defined over an extension \cite[Theorem 2.1 and Proposition 2.3]{LR}. Thus
\[
                  \Pr[\text{bad}]\le c(2D)^c q^{-h_0-1}.
\]

\paragraph{Good sections.}
For every translate $a\in V$, $F_v(a+Mu)$ has degree exactly $e$ with leading form $Q_v(Mu)$. If $c=1$, the univariate Weil bound \cite[Theorem 5.38]{LN} directly bounds the normalized sum by
\[
            (e-1)q^{-1/2}\le (4D+5)^3q^{-1/4}.
\]
For $c\ge2$, apply Katz \cite[Theorems 4(1) and 16(1)]{Katz}. Use $X=\PP^c$ embedded as a hyperplane in $\PP^{c+1}$. The hyperplane at infinity cuts $X$ smoothly, and the homogenization cuts its section at infinity in dimension $c-2$. The singular dimension there is $\delta_\infty\le h_0-1$ by \eqref{eq:bad} and Euler's identity. With the empty set of dimension $-1$, Katz's $\varepsilon=-1\le\delta_\infty$. His numerical data are $(N,r,D_1,d_{\rm Katz})=(c+1,1,1,e)$. The constant is exactly
\[
 (4\max\{1+D_1,e\}+5)^{N+r}=(4e+5)^{c+2}\le(4D+5)^{c+2}.
\]
After division by $q^c$, the bound is
\[
 (4e+5)^{c+2}q^{-(c-1-\delta_\infty)/2}
 \ \le\ (4D+5)^{c+2}q^{-c/4}.
\]
A uniform $a$ restores the ambient average even for rank-deficient $M$. Bounding bad sections trivially and using $c\le 2^c$, we get
$\beta^2\le ((4D+5)^3+4D)^c q^{-c/4}\le q^{-c/8}$.
\end{proof}

\section{Coordinate coefficients and a finite Taylor correction}\label{sec:form}
Here $K$ is a perfect field. In positive characteristic write $p=\operatorname{char}K$. In characteristic zero omit all $p$th-power terms. Let $P\in K[Y_1,\ldots,Y_n]$ be a form of degree $D\ge2$ and $c=\codim_{\overline K}\Crit(P)$. For a set $J$ of coordinates let $E_J$ denote the coordinate embedding and put
\[
                 R_c=\binom{c+D-1}{D-1}-1.
\]

\begin{lemma}[Coordinate completion]\label{lem:coordinate}
There is a set $J$ of size $c$ such that, writing
$P(Y+E_JZ)=\sum_\alpha P_\alpha(Y)Z^\alpha$, we have
\begin{equation}\label{eq:span}
 \nabla P\in\Span_{K(Y)}\{\nabla P_\alpha:1\le|\alpha|\le D-1\}.
\end{equation}
There are at most $R_c$ displayed generators. Each $P_\alpha$ is a coordinate Hasse coefficient of degree $D-|\alpha|$ or is zero.
\end{lemma}
\begin{proof}
Take a maximal-dimensional irreducible component of $\Crit(P)$ over $\overline K$ with its reduced structure. Its coordinate functions generate its function field, so $n-c$ of them form a transcendence basis. Take $J$ complementary to those coordinates. Send the basis to the corresponding entries of the generic vector $Y$, and embed the residual algebraic extension into $\overline{K(Y)}$. Thus there exists $\zeta$ in this extension with $Y+E_J\zeta$ on the component.

Differentiate the expansion with respect to $Y$ while $Z$ is still independent. Then set $Z=\zeta$. The coefficients of $Z$-degree $D$ are constants, so
\[
       0=\nabla P(Y)+\sum_{1\le|\alpha|\le D-1}\zeta^\alpha\nabla P_\alpha(Y).
\]
The ranks of the coefficient matrix and its augmentation are invariant under scalar extension. Their equality proves \eqref{eq:span} over $K(Y)$. No derivative of $\zeta$ is taken. Neither separability of the projection nor a rational point of the component is required.
\end{proof}

\begin{proof}[Proof of \cref{thm:strength}]
Assume $K$ is infinite or $|K|>DR_c$. We seek a representation
\begin{equation}\label{eq:decomp}
 P=Q^p+\sum_{\nu=1}^{l} A_\nu B_\nu,\qquad l\le (D-1)R_c ,
\end{equation}
with the power term omitted in characteristic zero or when $p\nmid D$.
Choose $H_1,\ldots,H_s$ among the $P_\alpha$ so that their differentials form a basis for the row space on the right of \eqref{eq:span}. Write $H=(H_i)_i$ and choose $s$ pivot columns $B$ with nonzero minor $\Delta=\det\partial_B H$ of degree at most $Ds$. For $s=0$ take $\Delta=1$. A center $z$ with $\Delta(z)\ne0$ exists. Over a finite field a uniform center works with probability at least $1-Ds/|K|$. It suffices to keep $H$ constant through degree $D-1$.

\paragraph{Cancel the linear term.}
Solving on the pivot columns in \eqref{eq:span} gives the polynomial identity $\Delta\,dP=\sum_i b_i\,dH_i$ by Cramer's rule. Set
\[
 \lambda_i=b_i(z)/\Delta(z),\qquad P^*=P-\lambda\cdot H,\qquad
 \Delta\,dP^*=\sum_i (b_i-\lambda_i\Delta)\,dH_i .
\]
The multipliers on the right all vanish at $z$. The degree-$D$ part of $P^*$ is still $P$.

\paragraph{Correct one degree at a time.}
Let $\mathfrak m=(Y_1,\ldots,Y_n)$. Put $R=\sum_{j=1}^{D-1}R_j$ with each $R_j$ homogeneous of degree $j$, and set $\Phi=z+Y+E_BR$. To achieve $H(\Phi)-H(z)\in(\mathfrak m^D)^s$, use
\begin{equation}\label{eq:jet}
 R_j=-(\partial_BH(z))^{-1}
 [u^j]H\left(z+uY+E_B\sum_{1\le i<j}u^iR_i(Y)\right).
\end{equation}
Indeed, adding $R_j$ changes the degree-$j$ term by $\partial_BH(z)R_j$ and leaves lower degrees unchanged. Now apply the chain rule in the polynomial ring.
\[
 \Delta(\Phi)\,d(P^*\circ\Phi)
   =\sum_i(b_i-\lambda_i\Delta)(\Phi)\,d(H_i\circ\Phi).
\]
Each coefficient on the right lies in $\mathfrak m\,\mathfrak m^{D-1}=\mathfrak m^D$. Since $\Delta(\Phi)$ has nonzero constant term, it is a unit modulo $\mathfrak m^D$. Thus $d(P^*\circ\Phi)$ has no term of degree below $D$. The degree-$D$ part of $P^*\circ\Phi$ has zero gradient. It vanishes in characteristic zero or when $p\nmid D$. Otherwise each exponent is divisible by $p$ and perfection gives a $p$th power $Q^p$.

\paragraph{Count the products.}
Introduce independent corrections $W$ and telescope in a fixed coordinate order. This gives
\[
 P^*(z+Y+E_BW)-P^*(z+Y)=\sum_{i=1}^s W_i C_i(Y,W).
\]
Each difference is divisible by the corresponding $W_i$. Substitute $W=R$ and take the degree-$D$ part. The term without corrections is $P(Y)$, so
\[
       P(Y)=Q(Y)^p-\sum_{i=1}^s\sum_{j=1}^{D-1}
             (R_j)_i(Y)\,[C_i(Y,R(Y))]_{D-j}.
\]
Here brackets with a degree subscript denote homogeneous components. This gives \eqref{eq:decomp}. The power, when present, contributes at most the one product $Q\cdot Q^{p-1}$.
\end{proof}

For a smaller finite field choose the least $m\ge1$ with $q^m>DR_c$. The strength bound holds over $\F$ with an additional factor $m$. Decompose over $\mathbb F_{q^m}$, expand the first factor of each product in a ground-field basis $(b_i)$, and apply an $\F$-linear projection $\ell$ with $\ell(1)=1$ to the identity. A product $(\sum b_i A_i)B$ becomes $\sum A_i\ell(b_i B)$. This observation concerns strength alone. The main proof uses centers in the original field.

\paragraph{Why use the coordinate step?}
At a smooth geometric point on a maximal component of the critical set, one could use local equations of that component, in the spirit of \cite[Lemma 2.4]{KLP}. This need not provide a ground-field center or equations whose coefficients are controlled by the original circuit. \Cref{lem:coordinate} makes the equations literal coordinate coefficients of $P$ and allows a random center off the critical locus.

\section{Iteration and the cost of representing the witness}\label{sec:iterate}
\subsection{Descent to a linear form}
Start with the scalar phase from \cref{sec:model}, of gap at least $q^{-a}$ for $a=t+1$. At any step of actual degree $D\ge2$, use \cref{lem:shift}. In its first case take a successful shift. In its second case \cref{prop:bias} applied to the auxiliary ambient phase gives $c\le16(a+1)$ for the original leading form $P$. Apply \cref{thm:strength} to this $P$ with a fresh uniform ambient center. The number $s$ of pivots and the product count $l$ satisfy $s,l=O_d((a+2)^{D-1})$.

For the trace character, $\chi(Q^p)=\chi(Q)$. For each product use the identity
\[
 \chi(AB)=q^{-1}\sum_{u,v\in\F}\chi(uA+vB-uv),
\]
obtained by summing over $v$ first. Applying it to all $l$ products expresses $\chi(f)$ as a sum of $q^{2l}$ phases with coefficients of magnitude $q^{-l}$. Hence for some $u_\nu,v_\nu$ we have
\[
 f'=f-P+Q+\sum_{\nu=1}^l (u_\nu A_\nu+v_\nu B_\nu),
 \qquad \deg f'<D,\qquad \delta(f')\ge q^{-a-l}.
\]
Take $Q=0$ when absent. The constants $-u_\nu v_\nu$ affect only the phase factors.

\paragraph{Budget and success.}
In both cases the new exponent satisfies $a'+2=O_d((a+2)^{D-1})$. Actual degrees strictly decrease. The product of the successive exponents $D-1$ is at most $(d-1)!$. At every prefix $a,s,l,R_c$ when applicable are at most $O_d((t+2)^{(d-1)!})$. Consequently $DR_c/q=o(1)$ and a random center works with probability at least $1/2$ for large $n$. This induction uses the prefix bound before choosing the next center. For $d=1$ no step is needed.

At a decomposition step record $J$, the basis indices and pivot columns, the $s^2$ entries of the inverse pivot matrix, $\lambda$, and the lower-degree frequency. Multi-indices have weight at most $d$, so each needs only $O_d(1)$ coordinate labels. The cost is $O_d(1+c+s^2+l)$ scalars or indices per step, hence $O_d(\cB)$ in all. This accounts for the factor two in the exponent $e_d$ for $d\ge2$.

Reserve $r=d$ independent uniform $U$ directions and $r'=d$ independent uniform $V$ directions. Each step needs just one fresh shift or one fresh center. The case and a continuation can be chosen for each prefix before sampling the next slots. Multiplying the conditional success bounds gives a fraction at least $q^{-O_d(\cB)}$ of the full direction space. For each good point list separately, group successful samples by discrete choices, degrees and scalar data. There are at most $q^{O_d(\cB)}$ groups, since $q\ge n$ and each discrete label has $n^{O_d(1)}$ possibilities. A largest group still has density at least $q^{-O_d(\cB)}$.

\paragraph{The twisted dual vector.}
A nonzero gap rules out constants. For an affine phase the gap is nonzero only if its linear coefficient vector $w'$ is nonzero and annihilates $U$. For $1\le j\le d$ let $\tw_j$ be the largest power of $p$ at most $d/j$. Set $\tw=\tw_1$ and $w_i=(w'_i)^\tw$. This single twist suffices for every path, as shown below. On all samples in the retained group,
\begin{equation}\label{eq:dual}
           w\ne0,\qquad \sum_i w_i(x_i^\tw)^j=0\qquad(0\le j<k).
\end{equation}

\subsection{One inverse matrix for all coefficients}\label{sec:repr}
Let $m_0$ be the number of free scalar inputs to a frozen circuit, apart from the formal word coordinates. Constants common to a class of rows are fixed. Evaluate at $y=0$ but retain the input rows for $y$ as perturbation sources. Split division into reciprocal and multiplication. In topological order write $J_0$ for the strictly lower triangular matrix of first derivatives of the local gate rules with respect to their predecessors. Add weights for repeated edges. For $g=1/f$ store $g(0)^2$ as one extra value to make its edge weight $-g(0)^2$ linear in stored coordinates. The extra value needs no propagation row.

Collect all inputs, gate values and auxiliary squares in $u_0$. Whenever the rank argument admits further free scalars, append any that the original circuit does not use as passive input coordinates. Each has a zero row in $J_0$ and its value is copied into $u_0$. This convention includes the later parameters $\mu$, any unused frequencies and the inverse pivot entries. It consumes no arithmetic gates and increases the matrix order by $O(1)$ per scalar. Use
\begin{equation}\label{eq:matrix}
 A_0=\diag\left(I-J_0,\begin{pmatrix}1&0\\u_0&I\end{pmatrix}\right),
 \quad B_0=A_0^{-1},\qquad R=(I-J_0)^{-1}.
\end{equation}
The order $N$ and the number $S$ of stored coordinates are $O(T+n+m_0+t)$. Both matrices have constant coordinates equal to one. Their second blocks record $u_0$ and $-u_0$, respectively.

\begin{lemma}[Coefficient representation]\label{lem:repr}
For fixed discrete choices, the coordinates of $w$ on the retained samples are polynomials of joint degree $O_d(1)$ in the entries of $B_0$, the direction coordinates and the recorded field scalars.
\end{lemma}
\begin{proof}
In the original circuit the homogeneous perturbations of order one propagate by $R$. At every higher order $j$, the still unknown order-$j$ part of a product propagates along $J_0$ and its source is a sum of products of lower-order terms. For $fg=1$ the same computation gives the local derivative $-g(0)^2$ and a lower-order source multiplied by $-g(0)$. Solve once per order with the same $R$. Coefficient by coefficient this gives bounded degree in $B_0$ through order $d$. The degree restriction on the outputs makes these orders sufficient, regardless of gate degrees.

Coordinate expansion uses binomial coefficients. Translation and \eqref{eq:jet} use a bounded number of successive polynomial operations on coefficients. Each product has a bounded number of factors depending only on $d$. Summing over arbitrarily many indices does not increase degree. The inverse pivot entries are recorded scalars, so no pivot determinant enters the degree count. In the telescoping formula one can first collect coefficients with independent correction variables and then substitute the corrections.

For a root stage, coefficients of $Q$ are inverse Frobenius images of the coefficients at exponents divisible by $p$. In particular
\begin{equation}\label{eq:frob}
 \big([Z^\alpha]Q(Y+E_J Z)\big)^p
       =[Z^{p\alpha}](Q^p)(Y+E_J Z).
\end{equation}
For every positive degree $j$, carry the $\tw_j$th powers of the coefficients of that degree. We never need the constant term of the current phase to compute a positive-degree coefficient. In a translation, degree $j$ draws only on degrees $k\ge j$. Since $\tw_k\mid\tw_j$, we can raise those stored values to $\tw_j/\tw_k$. In a decomposition the factors are built solely from degree $D$ and the recorded auxiliary data. The same rule applies since the factors have lower degree. Frobenius distributes through the additions and products, including the finite recursion \eqref{eq:jet}.

The only root operation produces $Q$ of degree $j=D/p$. Here $\tw_j=p\tw_D$, so a coefficient $b$ of $Q$ is already available in the required form $b^{\tw_j}=(b^p)^{\tw_D}$. Thus every step uses only polynomial expressions, with powers at most $d$. There are fewer than $d$ descent steps. This bounds joint degree independently of the monomial count.

Use the selected degrees and retain only the prescribed exponent slots even on other formal inputs. The resulting polynomials agree with the desired values on the successful samples. All further extensions of scalars are performed on these polynomials after roots have been removed.
\end{proof}

\section{An evaluation-rank bound for shared circuits}\label{sec:rank}
The preceding representation mentions a matrix with quadratically many entries. Treating them as independent would lose the lower bound. We use the multidegrees of the graph of matrix inversion to charge them jointly. All varieties in this section are over an algebraically closed field of arbitrary characteristic.

\subsection{Multidegrees of inversion}
Let $D_0=N^2-1$ and let $\Gamma\subset\PP^{D_0}\times\PP^{D_0}$ be the graph closure of $[A]\mapsto[A^{-1}]$ on invertible matrices. With $H_A,H_B$ the two hyperplane classes set
$\delta_i=\int_\Gamma H_A^{D_0-i}H_B^i$.

\begin{lemma}\label{lem:inverse}
We have $\delta_0=1$ and, for $1\le i\le D_0$,
\begin{equation}\label{eq:inverse}
 \delta_i\le \sum_{1\le j\le\min(N-1,\sqrt i)}
 3^{i-1}\binom{2Nj-j^2}{i}\le (12\mathrm e N/\sqrt i)^i .
\end{equation}
\end{lemma}
To see the scale of this estimate, a general $i$-plane in the matrix space meets only matrices of corank $j\le\sqrt i$. On the boundary of inversion the two kernels then require only $O(N\sqrt i)$ coordinates. Counting in those coordinates gives the binomial coefficient in \eqref{eq:inverse}. \Cref{sec:invproof} gives the full calculation, independently of the circuit and the code.

\subsection{The frozen gate graph}
\begin{lemma}\label{lem:eval}
Take a fixed circuit as in \eqref{eq:matrix}, with $m_0\ge1$ free inputs $u$ and nonempty open domain. Form any matrix whose rows are admissible inputs and whose columns evaluate polynomials in $u,B_0$ of bidegree at most $(D_x,D_B)$. For $R_*=\lceil N/\sqrt{m_0}\rceil$ its rank is at most
\begin{equation}\label{eq:rank}
 2^{S+O(m_0)} R_*^{m_0}
 \binom{m_0+\max\{\lceil D_x/R_*\rceil,D_B\}}{m_0}.
\end{equation}
\end{lemma}
\begin{proof}
Let $G$ be the reduced graph closure of $([1:u],[B_0])$ and write $e_i$ for the intersection number of $m_0-i$ first-factor and $i$ second-factor hyperplanes. We claim
\[
                              e_i\le 2^S\delta_i .
\]
\paragraph{Gate equations.}
First slice the input space by $m_0-i$ general hyperplanes. In the $A_0$ coordinates the closure of the remaining gate graph has dimension $i$ and degree at most $2^S$. Indeed, each stored non-input quantity costs one equation of degree at most two, including $fg=1$ for reciprocal gates. The graph is obtained on the open set of valid denominators, and the map from stored coordinates to $A_0$ is affine linear with a linear recovery map.

For a general codimension-$i$ linear subspace $W$ in the second matrix space let
\[
 Z_i=\overline{\{[A]:\det A\ne0,\ [A^{-1}]\in W\}} .
\]
This has codimension $i$ and degree $\delta_i$ by slicing further with $D_0-i$ general $A$-hyperplanes. Inversion is an isomorphism on its domain and the graph boundary has smaller dimension.

\paragraph{Why the points count with weight one.} General mixed cuts avoid the boundary of $G$ by incidence dimension, since for each fixed boundary point the hyperplane conditions are independent in the parameter spaces. On the remaining open set the input slice is smooth. The lower block of $B_0$ contains $-u_0$ and a constant coordinate, so projection to $[B_0]$ is a locally closed immersion with a linear inverse on the image in the affine chart. Successive general hyperplanes cut this smooth image transversely by the hyperplane Bertini theorem for immersions \cite[Lemma 33.47.3, Tag 0FD6]{Stacks}. Thus $e_i$ counts reduced points on that open set. They are isolated points of the intersection of the sliced $A_0$ graph and $Z_i$. The refined B\'ezout inequality \cite[Theorem 12.3 and Example 12.3.1]{Fulton} bounds their number by $2^S\delta_i$, even if the projective closures have excess intersection elsewhere.

\paragraph{From degree to rank.}
Under the Segre--Veronese embedding of bidegree $(R_*,1)$, the degree of $G$ is
\[
 \sum_{i=0}^{m_0}\binom{m_0}i R_*^{m_0-i}e_i
       \le 2^{S+O(m_0)}R_*^{m_0}.
\]
Indeed, $N/R_*\le\sqrt{m_0}$ and $(m_0/i)^{i/2}\le\exp(m_0/(2\mathrm e))$ for $i>0$. Pad the two degrees with constant coordinates to $(R_*j,j)$, where $j=\max\{\lceil D_x/R_*\rceil,D_B\}$. Each monomial of this bidegree is a product of $j$ embedding coordinates. The rank is bounded by the degree-$j$ Hilbert function of the embedded graph. Its reduced closure is irreducible and equidimensional over the algebraically closed field, so Chardin's bound \cite{Cha} gives \eqref{eq:rank}.
\end{proof}

\paragraph{The only consequence needed below.}
If $D_x=O(m_0 A)$, $D_B=O(m_0 L)$ and $R_*L=O(A)$ with $L\ge1$, then the rank is at most $2^{S+O(m_0)}A^{m_0}$. Indeed, the binomial coefficient in \eqref{eq:rank} is at most $(O(1+A/R_*))^{m_0}$ by $\binom{u+v}{u}\le(\mathrm e(1+v/u))^u$. The weight $R_*$ cancels.

\section{From successful directions to a rank lower bound}\label{sec:comparison}
\subsection{A common field of parameters}
For each good list the chosen group has density at least $q^{-C}$, where $C=O_d(\cB)=o(n)$ is a common upper bound on the loss exponent. Fix all its auxiliary choices, including scalar values, for this list only. Write $\xi_i=x_i^\tw$. By \cref{lem:repr}, the vector $w$ has bounded polynomial degree in the direction entries. Parameterize the legal directions by $v_i^{(j)}=G_j(x_i)$ with $\deg G_j<k$. The coefficients of the $G_j$ and the unrestricted directions give $M=rk+r'n$ parameters. Since the points are distinct, this parameterization preserves uniform measure.

Choose a coordinate $i_0$ nonzero on at least a $1/n$ fraction of the successful samples. Adjoin a variable $z$ and impose $zw_{i_0}=1$ along with the moment equations in \eqref{eq:dual}. There are at least $q^{M-C-1}$ solutions as $q\ge n$. The equations have degree bounded by a constant $\Delta$ depending only on $d$, since the points and the scalar data are fixed in this step.

\begin{lemma}\label{lem:dense}
The solution set has an irreducible component over $\bF$ of dimension at least $M-O_d(C+1)$.
\end{lemma}
\begin{proof}
Let $c_0$ be the actual codimension of the nonempty solution set in $\A^{M+1}$. Intersect $c_0$ general linear combinations of its equations. At each step the components obtained so far have larger dimension than the solution set, so a general combination cuts every one properly. This gives a containing set of dimension $M+1-c_0$ and cumulative degree at most $\Delta^{c_0}$. Thus \cite[Theorems 1.1 and 2.1]{LR} gives
\[
 q^{M-C-1}\le \Delta^{c_0} q^{M+1-c_0},\qquad
 c_0\le\frac{C+2}{1-\log_q\Delta}\le 2(C+2)
\]
for sufficiently large $q$. A largest component has dimension at least $M-2C-3$.
\end{proof}

Take a generic point of this component. Since $z$ is determined, choose a transcendence basis from the $M$ original parameters. Denote its index set by $S_\Lambda$ and its values by $\Lambda$ in index order. The other parameters are denoted by $\mu$. For all lists with the same $S_\Lambda$ the function fields can be embedded into a common $\overline{\F(\Lambda)}$ with identical basis values. The $\mu$ can differ from row to row. The equations and nonvanishing in \eqref{eq:dual} hold at these generic points. At the generic point, a recorded pivot inverse need no longer invert the Jacobian at the new center. The descent is complete. We use only the fixed polynomials from \cref{lem:repr}, their moment equations and $zw_{i_0}=1$. These equations hold on the component by construction. For the rank upper bound we may then treat $\mu$ as free inputs.

\paragraph{Independent positions.}
The twisted points are distinct and the Vandermonde equations imply $|\supp w|\ge k+1$. Select $k$ positions in the support. For each $G_j$, replace its coefficient parameters temporarily by its values at these $k$ points. This is an invertible linear change of coordinates over the ground field. In the changed coordinates a transcendence basis still omits at most $O_d(C+1)$ entries. Exclude every position with a missing legal-direction value. There remain enough positions to choose $I$ of size $m=\lfloor k/3\rfloor$ such that all $rm$ values $(G_j(x_i))_{i\in I,j\le r}$ are jointly algebraically independent over $\bF$. This second basis is used only to certify independence. We return to the original coefficient basis $S_\Lambda$ for the common field and the rank count.

\paragraph{Counting classes.}
For a suitable $C_1=O_d(C+1)$, the number of possible complements of the original index set $S_\Lambda$ is at most
\[
             \sum_{j=0}^{C_1}\binom{M}{j}
             \le 2^{O_d(\cB\log n)}.
\]
The complement determines the labels of the $\mu$, never their values. Fixing $I$, a template, the type of descent, all discrete labels and $S_\Lambda$ therefore costs at most $2^{b+O_d(n+\cB\log n)}$ classes. In particular field-valued choices varying across point lists do not incur a factor $q^{O(\cB)}$ here.

\subsection{Separating sets and orders}
Choose a largest class of good lists. Put
\[
 L=\min\{1+\lfloor(q-n)/m\rfloor,\ \lfloor n^{1/(4(r+1))}\rfloor\}.
\]
Sample without replacement $n-m$ ordered outside points and $m$ labeled pools of $L$ points each. Select one point per pool and permute the selections into $I$. Each fixed selection and order gives a uniform ordered point list under the initial sampling. By averaging, fix the outside points and the pools so as to retain at least
\begin{equation}\label{eq:configs}
        (\eta/2)\,2^{-b-O_d(n+\cB\log n)}L^m m!
\end{equation}
configurations in the chosen class. Rows of the evaluation matrix correspond to retained configurations and columns to target configurations. All row data are taken at the generic points constructed above.

\paragraph{The point set.}
For a target, arrange the unselected points into $L-1$ layers, one point per pool in each layer. For each layer let $F(X)=\sum_{\ell=0}^m F_\ell X^\ell$ be the monic polynomial with roots the $\tw$th powers of its points. Form the exterior moments $M_j=-\sum_{i\notin I}w_i\xi_i^j$. For every row, \eqref{eq:dual} gives
\[
 \left(\sum_{\ell=0}^m F_\ell M_{a+b+\ell}\right)_{0\le a,b<m}
  = V_I\diag\big(w_i F(\xi_i)\big)_{i\in I}V_I^\top,\qquad
  (V_I)_{ai}=\xi_i^a .
\]
The largest moment index is $3m-2<k$. All selected weights are nonzero. Multiplying these $L-1$ determinants gives a nonzero value precisely for the target set. Its degree in $w$ is $m(L-1)$. Only exterior points, common to all rows, enter its coefficients.

\paragraph{The order.}
Use a row $b(X,Y)$ of $m$ monomials in $X,Y_1,\ldots,Y_r$. For column $e=0,\ldots,m-1$, write $e$ in mixed radices $A,B,\ldots,B$, with $AB^r\ge m$,
\[
 e=e_0+A\sum_{j=1}^r e_j B^{j-1},\qquad
 b_e=X^{e_0}\prod_{j=1}^rY_j^{e_j},\qquad 0\le e_0<A,\quad 0\le e_j<B .
\]
Write $G=(G_1,\ldots,G_r)$ and $Y_i=G(x_i)$. For ordered target points $(a_i)_{i\in I}$, let $M_a$ have rows $b(a_i,G(a_i))$. Always compute $G$ from the \emph{current} configuration's $\mu$ and the common $\Lambda$. With $\mathbf e_i$ the coordinate column, use the single selector
\[
             \prod_{i\in I}\bigl(b(x_i,Y_i)\operatorname{adj}(M_a)\mathbf e_i\bigr) .
\]
Once the point set matches, $x_i=a_j$ for some $j$. By $M_a\operatorname{adj}(M_a)=\det(M_a)I_m$, the $i$th factor equals $\id_{i=j}\det M_a$, even for singular $M_a$. Thus a wrong order gives zero.

For the correct order, the $Y_{i,j}$ are jointly algebraically independent over $\bF$. To see that the determinant polynomial is nonzero, specialize $Y_{i,j}=a_i^{AB^{j-1}}$. Its $(i,e)$ entry becomes $a_i^e$, giving the ordinary Vandermonde determinant. This specialization only tests a polynomial over $\bF$. It imposes no new requirement on $G$ or $\Lambda$.

\subsection{Rank comparison}
Multiplying the set and order selectors gives a diagonal matrix of rank at least \eqref{eq:configs}. Take $B=L$ and $A=\lceil m/L^r\rceil$. Regard $x_I,Y,\mu$ as separate variables for the order selector. Each $G(a_i)$ is affine in $\mu$ over the common field. Counting the $m$ evaluation rows and $m$ cofactors gives
\[
                 \deg_{x_I}\le mA,\qquad \deg_Y\le rmB,\qquad
                 \deg_\mu\le r m^2 B .
\]
Expand this selector in $\mu$ alone. There are $O_d(C+1)$ such variables and the degree is polynomial in $n$, hence at most $2^{O_d((C+1)\log n)}$ monomials. Each acts by row scaling. The coefficients are polynomials in $x_I,Y$ determined by the target and the common field.

Now treat the $rm$ internal legal-direction values as separate variables. The exterior legal-direction values and all ambient directions are affine in $\mu$ over the common field. By \cref{lem:repr}, the internal values have combined degree $O_d(mL)$ in the product of selectors. Expanding in them costs at most
$\binom{rm+O_d(mL)}{rm}\le(C_dL)^{rm}$
terms, each again giving a row scaling. This use of subadditivity of rank does not require independence among the row scalars.

The remaining free inputs are $x_I$, $\mu$, history, auxiliary data and the extra frequencies and pivot inverses. With the passive coordinates of \cref{sec:repr}, all $m_0=m+O_d(\cB)$ inputs occur in $u_0$. With $B_0$ as in \eqref{eq:matrix}, the remaining bidegree satisfies
\[
                D_x=O_d(mA),\qquad D_B=O_d(mL).
\]
Indeed, the set selector uses only the degree-$O_d(1)$ expressions for $w$ and fixed exterior moments' coefficients. Each remaining auxiliary scalar, including any $\mu$ inside $w$, occurs linearly in the $-u_0$ block of $B_0$ and counts toward $D_B$. Explicit powers of the current points enter only through $b(x_i,Y_i)$. All gate denominators are valid on the retained rows.

The matrix order $N$ and the number of stored coordinates $S$ are both $O_d(T+n)$. Hence $R_*=O_d(\sqrt n\log n)$, whence
$R_*L^{r+1}=O_d(n^{3/4}\log n)=o(m)$ and $R_*L=O_d(A)$. Apply the consequence of \eqref{eq:rank} at the end of \cref{sec:rank} and include the row scalings. The total rank is at most
\[
        2^{O_d(T+n+\cB\log n)}A^m L^{rm}
              \le 2^{O_d(T+n+\cB\log n)}m^m ,
\]
since $A^{m_0-m}\le2^{O_d(\cB\log n)}$ and $AL^r\le m+L^r\le2m$. Compare with \eqref{eq:configs} and use $m!\ge(m/\mathrm e)^m$. We obtain
\[
 m\log L\le b+O_d(T+n+\cB\log n)+O(\log(1/\eta)).
\]
Here $m=\Theta_\rho(n)$ and $\log L=\Omega_d(\log H)\to\infty$. This contradicts the subsequence assumption in \cref{sec:model} and proves \cref{thm:main}.\hfill$\square$

\newpage
\section{Application to protocols for word proximity}\label{sec:proto}
\begin{corollary}[Honest arithmetic cost]\label{cor:protocol}
Suppose an honest strategy and a verifier induce the frozen model of \cref{def:frozen} with a constant acceptance gap, including a common implementation on all of $V$. Let $T_{\rm P}$ and $T_{\rm V}$ be worst-case arithmetic budgets sufficient to generate the joint observations. If
\[
 T_{\rm V}+b+\cB\log n=o(n\log H),
 \qquad\text{then}\qquad T_{\rm P}=\Omega_{d,\eta,\rho}(n\log H).
\]
\end{corollary}
\begin{proof}
Compose the frozen circuits, retaining any shared gates, so $T\le T_{\rm P}+T_{\rm V}$. Apply \cref{thm:main}.
\end{proof}

\paragraph{Where the gap comes from.}
Suppose legal words have honest acceptance at least $\alpha$ and every strategy on words at relative distance greater than $\varepsilon$ has acceptance at most $\beta<\alpha$, with a constant separation. For a uniform ambient word the probability of being within that distance is at most
\[
        q^{k-n}\sum_{j\le\varepsilon n}\binom nj(q-1)^j
                       \le 2^n q^{k-(1-\varepsilon)n}.
\]
Whenever this upper bound is $o(1)$, the same extended honest strategy on ambient words gives a gap of at least $\alpha-\beta-o(1)$. This holds, for example, when $k/n\le1-\varepsilon-\kappa$ for fixed $\kappa>0$. The extension must respect the protocol's timing, including when each oracle is fixed. An arithmetic bound promised only on legal inputs needs a separate extension argument.

\paragraph{What to count.}
Fix all coins and a record. Count a direct query to $y$ as one linear observation and a message in $\F^s$ as $s$ observations if the whole message is visible. For a previously committed oracle count the returned field elements. With fixed wiring elsewhere, $t$ choices among $n^{O(1)}$ addresses add $O(t\log n)$ template bits. A verifier may hash the recorded values or choose its next address from them. A digest computed from an unread table cannot be treated as a free function of that record.

\paragraph{Folding protocols.}
On a fixed fiber $\{a_1,\ldots,a_s\}$ the value at a fixed challenge $r_0$ of the local interpolant is
\[
              \sum_{j=1}^s y_j\prod_{\ell\ne j}
                \frac{r_0-a_\ell}{a_j-a_\ell}.
\]
This gives a linear frozen observation for FRI-style folds \cite{FRI}. In STIR \cite[\S2 and the protocol construction]{STIR}, subtracting an interpolant of disclosed values and dividing by a fixed vanishing polynomial off its roots preserves affine dependence. The schedules in these protocols exploit structured evaluation domains. The displayed formula alone supplies no such schedule or proximity guarantee when the evaluation list $x$ is sampled uniformly without replacement.

\paragraph{Constraints and interleaving.}
In WHIR \cite[Construction 5.1]{WHIR}, fixing the challenges makes restriction of the represented polynomial linear. With a fixed weight of bounded degree in the value argument, an individual weighted sumcheck message has bounded degree in a linear representation of the word. The construction gives the honest prover a polynomial representation and uses smooth cosets. An application here must include the cost of obtaining that representation from arbitrary evaluation words and verify the degree bound across the whole execution. In Ligero \cite[\S4]{Lig}, fixed row combinations are linear, but opening a column of height $s$ reveals $s$ field values. Counting it as one scalar query can change the asymptotic conclusion. An interleaved instance must also be related to the single-word experiment.

These comparisons describe operations that fit the observation rule. None of the named protocols is asserted to satisfy all hypotheses as published. Fixed structured domains, free point-specific preprocessing, and input-dependent operations on hidden values require separate accounting. If unrestricted full-word access is free, the verifier can decide by interpolation without a prover.

\appendix
\section{Two checks on the descent argument}\label{sec:examples}
\paragraph{A single orbit can miss a contraction.}
Suppose $p>3$, $k\ge2$ and $a,b$ are distinct points outside the evaluation list. Write $L_a,L_b$ for evaluation of the message polynomial at $a,b$ and extend both functionals linearly to $V$. The space $W=U\cap\ker(L_a-L_b)$ has codimension one in $U$. For $s\ge1$, let $v=(g(x_i))$ have $\deg g<k-s$ and require $x^jv\in W$ for $0\le j\le s$ with componentwise products. Then $g(a)=g(b)$ and $ag(a)=bg(b)$, so $g(a)=g(b)=0$. The entire orbit is killed by $L_a$. The unnormalized full polarization of $L_a^2(L_a-L_b)$, contracted on $u,v\in W$, is $2L_a(u)L_a(v)(L_a-L_b)$. The third slot ranges over $V$. The image of $W\times W\to V^*$ spans the line through $L_a-L_b$, as witnessed by $u=v=\mathbf 1$. Requiring either argument to lie on the orbit makes the contraction zero.

\paragraph{A quartic product.}
In odd characteristic let $6\le n<q$ be even and $Q_1=\sum y_i^2$, $Q_2=\sum a_i y_i^2$ with distinct nonzero $a_i$. Every nonzero pencil member has rank at least $n-1$. The identity
\[
        \chi(uv)=q^{-1}\sum_{s,t\in\F}\chi(su+tv-st)
\]
and the quadratic difference bound give $\E_V\chi(Q_1Q_2)=q^{-1}+O(q^{1-(n-1)/2})$. The event $Q_1=0$ alone would give no lower bound because other fibers may cancel. A linear space on which the product vanishes identically must kill one of the two forms and hence has codimension at least $n/2$. Yet for $P=Q_1Q_2$ we have
\[
            [z^2]P(y+ze_i)-4a_i y_i^2=Q_2(y)+a_iQ_1(y).
\]
Two coordinates recover the factors. A perturbation vanishing on $U$ can change these coefficients. \Cref{lem:shift} applies to the entire perturbed polynomial and requires no identification of the original factors.

\paragraph{Scope of verification.}
The \href{https://github.com/ECUsam/rs-observations-lean/tree/4556cbd7261c85b4a90e1cc314bb30589f2576cc}{Lean 4 repository (commit \texttt{4556cbd7261c})} contains proofs of eight lemmas on scalar descent, Frobenius coefficients, homogeneous polynomials with zero gradient and filtered Hankel determinants. The geometric estimates and the main theorem remain paper proofs.

\section{Multidegrees of the inverse matrix map}\label{sec:invproof}
We prove \cref{lem:inverse} by cutting the boundary of the inversion graph. We first identify the divisors and their multiplicities, then count their sections on a single chart per rank.
\begin{proof}
Birationality gives $\delta_0=1$. On the graph $AB=BA=\lambda I$, where $\lambda=(AB)_{11}$ is a section of bidegree $(1,1)$. This definition also works when $N$ vanishes in the field. On its zero locus, ranks $a,b$ satisfy $a+b\le N$. For fixed $A$ of rank $a$, the choices of $B$ are rank-$b$ maps from $\operatorname{coker} A$ to $\ker A$, up to scale. Projectivizing both matrices gives dimension
\[
 2Na-a^2-1+2(N-a)b-b^2-1=D_0-1-(N-a-b)^2 .
\]
Only complementary ranks $(N-j,j)$ can contribute divisors. Each such stratum is irreducible, since it is a single orbit under $(A,B)\mapsto(gAh^{-1},hBg^{-1})$.

\paragraph{A chart with one boundary coordinate.}
On the open set where the upper left $(N-j)$-block of $A$ and the lower right $j$-block of $B$ are invertible, call them $M,T_1$ and normalize one nonzero entry in each. Solving the two product equations gives
\[
 A=\begin{pmatrix}M&MX\\YM&YMX+\lambda T_1^{-1}\end{pmatrix},
 \qquad B=\begin{pmatrix}\lambda M^{-1}+XT_1Y&-XT_1\\-T_1Y&T_1\end{pmatrix}.
\]
These are regular coordinates with a regular inverse obtained by reading blocks. The parameter $\lambda$ is free and its nonzero locus is dense. Thus the chart belongs to the graph, and the boundary has multiplicity one along each complementary stratum. Its intersection with $D_0-i$ general $A$-hyperplanes and $i-1$ general $B$-hyperplanes has length $\delta_i+\delta_{i-1}$. These sections avoid the smaller-dimensional complements of the chosen charts by incidence dimension.

\paragraph{Counting one rank stratum.}
The general $i$-plane for $A$ misses corank $j$ if $j^2>i$. On the chart at $\lambda=0$, write
\[
 U=\binom{-X}{I_j},\qquad V^\top=(-Y,I_j),\qquad B=UT_1V^\top .
\]
There are $s-1$ affine parameters in $X,Y,T_1$, where $s=2Nj-j^2$. Impose all $Nj$ entries of $AU=0$ and the first $N-j$ columns of $V^\top A=0$. The remaining columns follow from $V^\top AU=0$. These $s$ equations determine exactly the same incidence scheme on the chart, since the invertible block of $A$ uniquely recovers $X,Y$.

Homogenize on $\PP^i\times\PP^{s-1}$. The $s$ equations have bidegree $(1,1)$ and the $i-1$ conditions on $B$ have bidegree $(0,3)$ after padding. The isolated length in the chart is bounded by
\[
 [z^iw^{s-1}](z+w)^s(3w)^{i-1}=3^{i-1}\binom{s}{i}.
\]
Here one uses the proper multihomogeneous divisor formula \cite[Theorem 1.11]{DKS} successively, discarding a component whenever it is contained in the next divisor. Such a component cannot lead to an isolated final point, since the remaining equations are too few to cut it to dimension zero. The classes of discarded effective cycles have nonnegative multidegrees, so omitting them can only decrease the count. At an isolated point the full list is a system of parameters in the regular ambient local ring, hence a regular sequence, so the local contribution is the scheme length. This argument also handles excess components at infinity.

Sum over $j$ and use $s\le2N\sqrt i$, $\binom{s}{i}\le(\mathrm e s/i)^i$ and $\sqrt i\le2^i$. Dropping $\delta_{i-1}\ge0$ gives \eqref{eq:inverse}.
\end{proof}

\end{document}